\documentclass[11pt]{amsproc}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage{bigdelim,booktabs}
\usepackage[letterpaper,hmargin=1.1in,vmargin=0.9in]{geometry}
\usepackage[numbers]{natbib}
\usepackage{fancyvrb,etoolbox}

\ifdefined\pdftexversion
  \DeclareMicrotypeSet*[protrusion]{maintext}{
    encoding={OT1,T1,TS1}
  }
  \DeclareMicrotypeSet*[expansion]{mainfonts}{
    encoding={OT1,T1,TS1},
    family={rm*,sf*}
  }
\fi

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={Scott Duke Kominers},
  pdftitle={Minimal Criteria for 3-Universality}
}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\allowdisplaybreaks[1]

\makeatletter
\patchcmd{\@maketitle}{\global\topskip8pc}{\global\topskip5.5pc}{}{%
  \PackageWarningNoLine{criteria-layout}{Could not adjust the title inset}}
\makeatother

\DefineVerbatimEnvironment{shellcommands}{Verbatim}{xleftmargin=1.5em}

\newenvironment{latticetable}[1]
  {\normalfont\small
   \setlength{\tabcolsep}{4.5pt}%
   \setlength{\aboverulesep}{1pt}%
   \setlength{\belowrulesep}{1.5pt}%
   \begin{tabular}{@{}#1@{}}\toprule}
  {\bottomrule\end{tabular}}

\makeatletter
\renewcommand{\subsubsection}{%
  \@startsection{subsubsection}{3}{\z@}%
    {-.65\baselineskip}{.22\baselineskip}{\normalfont\bfseries}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\la}[1]{\langle #1\rangle}
\newcommand{\emb}{\hookrightarrow}
\newcommand{\orthsum}{\mathbin{\perp}}
\newcommand{\minnorm}{\operatorname{min}}
\newcommand{\G}{\Gamma}

\title{Minimal Criteria for \(3\)-Universality}
\author{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University; and
  a16z Frontier Research}
\email{kominers@fas.harvard.edu}
\date{December 6, 2026}

\begin{document}

\begin{abstract}
We construct all minimal criterion sets for testing whether a
positive-definite, classically integral quadratic form represents every
ternary lattice. There are exactly \(48\) of them.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

The Conway--Schneeberger Fifteen Theorem states that a positive-definite,
classically integral quadratic form represents every positive integer as
soon as it represents the nine integers \(1\), \(2\), \(3\), \(5\), \(6\),
\(7\), \(10\), \(14\), and \(15\). None of the nine can be omitted: for
each of them, some such form represents every positive integer except that
one~\cite[\S6]{bhargava-2000-fifteen-theorem}. The nine integers therefore
comprise not only a finite test for universality but the unique minimal
such criterion set.

Analogous universality criterion questions apply to the representation of
lattices rather than integers. Throughout, a \emph{lattice} is a free
\(\Z\)-module of finite rank with a positive-definite, integral symmetric
bilinear form \((\,\cdot\,,\,\cdot\,)\). We write \(T\emb L\) and say that
\(L\) \emph{represents} \(T\) if there is an injective \(\Z\)-linear map
\(T\to L\) preserving the form. Representing an integer \(m>0\)
corresponds to representing the rank-\(1\) lattice \(\la{m}\).

A lattice is \emph{\(n\)-universal} if it represents every rank-\(n\)
lattice. In sets of lattices, we identify lattices up to isometry. An
\emph{\(n\)-universality criterion set} (or just \emph{\(n\)-criterion
set}) is a set of rank-\(n\) lattices such that any lattice representing
every member is \(n\)-universal. We call its members \emph{test lattices}:
\emph{binary test lattices} for \(n=2\) and \emph{ternary test lattices}
for \(n=3\). A rank-\(n\) lattice is \emph{compulsory for testing
\(n\)-universality} if it belongs to every \(n\)-criterion set. An
\(n\)-criterion set is \emph{minimal} if it has no proper subset that is
also an \(n\)-criterion set.

The finiteness theorem of Kim, Kim, and Oh guarantees the existence of a
finite criterion set for any family of integral lattices of bounded
rank~\cite{kim-kim-oh-2005-finiteness}. It leaves two questions: When is
the minimal criterion set unique? If there is more than one, must all
minimal criterion sets have the same cardinality? Kim, Kim, and Oh gave
a \(2\)-criterion set comprising the six binary test lattices listed in
Table~\ref{tab:binary-and-ternary-tests}%
~\cite[Theorem~2]{kim-kim-oh-1999-quinary}; the present author subsequently
showed that these lattices constitute the unique minimal \(2\)-criterion
set~\cite{kominers-2004-universality,kominers-2008-binary-criteria}.

Rank \(n=3\) is the first rank with more than one minimal \(n\)-criterion
set. We show that there are exactly \(48\) minimal \(3\)-criterion sets,
all of cardinality \(6\).

Write \(\orthsum\) for orthogonal direct sum, \(\la{d_1,\ldots,d_r}\) for
the lattice with diagonal Gram matrix
\(\operatorname{diag}(d_1,\ldots,d_r)\), and \(I_r=\la{1,\ldots,1}\) for
the rank-\(r\) lattice with all diagonal entries~\(1\). We identify each
Gram matrix with the lattice it defines and write
\[
  [a,u,b]=
  \left(\begin{smallmatrix}
    a & u\\
    u & b
  \end{smallmatrix}\right),
  \qquad
  A_2=[2,1,2],
  \qquad
  \G(a,b,c;u,v,w)=
  \left(\begin{smallmatrix}
    a & u & v\\
    u & b & w\\
    v & w & c
  \end{smallmatrix}\right).
\]

\begin{theorem}\label{thm:ternary-criteria}
A set of ternary lattices is a \(3\)-criterion set if and only if it
contains \(I_3\), \(\la{1}\orthsum A_2\), and \(\la{1,3,3}\), and meets
each of the sets \(\mathcal A\), \(\mathcal B\), and \(\mathcal C\) in
Table~\ref{tab:binary-and-ternary-tests}. The first three lattices are
precisely those compulsory for testing \(3\)-universality. Taking those
three test lattices and one from each of \(\mathcal A\), \(\mathcal B\),
and \(\mathcal C\) gives exactly the \(4\cdot3\cdot4=48\) minimal
\(3\)-criterion sets.
\end{theorem}

\begin{table}[htbp]
  \caption{The binary test column gives the \(2\)-criterion set of Kim,
    Kim, and Oh. The brace marks the three ternary lattices compulsory
    for testing \(3\)-universality. Each of \(\mathcal A\), \(\mathcal B\),
    and \(\mathcal C\) consists of the lattices in the two ternary
    columns of its row.}
  \label{tab:binary-and-ternary-tests}
  \centering
  \begin{latticetable}{clll}
      & Binary test \(T\) & \(\la{1}\orthsum T\) & Other ternary choices\\
    \midrule
    \ldelim\{{3}{*}[Compulsory\enspace]
      & \(I_2\)       & \(I_3\)                & \\
      & \(A_2\)       & \(\la{1}\orthsum A_2\) & \\
      & \(\la{3,3}\)  & \(\la{1,3,3}\)         & \\
    \addlinespace[2pt]
    \(\mathcal A\)
      & \(\la{2,3}\) & \(\la{1,2,3}\)
      & \(\la{3}\orthsum[2,1,3],\ \la{3}\orthsum[3,1,3],\ \G(3,3,4;1,1,-1)\)\\
    \(\mathcal B\)
      & \([2,1,3]\) & \(\la{1}\orthsum[2,1,3]\)
      & \(\la{2}\orthsum A_2,\ \G(2,3,3;0,1,1)\)\\
    \(\mathcal C\)
      & \([2,1,4]\) & \(\la{1}\orthsum[2,1,4]\)
      & \(\la{2,3,3},\ \G(3,3,4;1,1,1),\ \G(3,4,4;1,1,1)\)\\
  \end{latticetable}
\end{table}

The six test lattices under \(\la{1}\orthsum T\) in
Table~\ref{tab:binary-and-ternary-tests} comprise the only minimal
\(3\)-criterion set whose members all represent \(1\). For example,
replacing \(\la{1}\orthsum[2,1,4]\) by \(\la{2,3,3}\) gives another
minimal \(3\)-criterion set. In \(3\cdot2\cdot3=18\) of the \(48\)
minimal \(3\)-criterion sets, none of the three test lattices chosen from
\(\mathcal A\), \(\mathcal B\), and \(\mathcal C\) represents \(1\).
Exactly two of the \(48\) minimal \(3\)-criterion sets have all three
noncompulsory test lattices orthogonally indecomposable
(see Appendix~\ref{app:finite-computation}).

Oh showed that \(I_8\) and the root lattice \(E_8\) together give an
\(8\)-criterion set~\cite[remark after Theorem~3.1]{oh-2000-minimal-rank};
this is the unique minimal \(8\)-criterion set, as shown in later work
by the present author~\cite[Corollary~4.2]{kominers-2021-eight-universality}.
By contrast, Kim, Lee, and Oh proved that there are infinitely many
minimal \(n\)-criterion sets for each \(n\ge9\)%
~\cite[Proposition~2.5]{kim-lee-oh-2022-criteria}. Nonuniqueness was also
known for restricted families. Kim, Kim, and Oh gave two minimal
criterion sets for diagonal ternary lattices with entries that are
powers of \(2\)~\cite[\S3]{kim-kim-oh-2005-finiteness}, and Elkies, Kane,
and the present author gave examples in which the minimal sets have
different cardinalities~\cite[Theorem~2.1]{elkies-kane-kominers-2013-criteria}.
Kim, Lee, and Oh introduced a theory of \emph{recoverable lattices} to
analyze such examples~\cite{kim-lee-oh-2022-criteria}. For the full family
of lattices of a fixed rank over \(\Z\), Theorem~\ref{thm:ternary-criteria}
appears to give the first exhaustive list of minimal criterion sets in
a case where there is more than one of them.

The distinguished column \(\la{1}\orthsum T\) in
Table~\ref{tab:binary-and-ternary-tests} comes from adjoining \(\la{1}\)
to each binary test lattice---an idea the author originally introduced
in an unpublished part of his Research Science Institute
paper~\cite{kominers-2004-universality}. Section~\ref{sec:binary-to-ternary}
explains why this works by comparing the minimal-rank \(2\)- and
\(3\)-universal lattices.

To prove necessity, we construct families of ambient lattices whose
common exceptions are precisely the required sets of ternary test
lattices (Section~\ref{sec:necessity}). The same families guide
sufficiency: passing the tests forces short vectors in the orthogonal
complement of the unit directions, and these vectors yield a
\(3\)-universal sublattice of rank \(6\)
(Section~\ref{sec:sufficiency}). Our classification also
determines the inclusion-minimal nonempty ternary exceptional sets in
the sense of Chan and Oh~\cite{chan-oh-2022-exceptional-sets}.
Appendix~\ref{app:finite-computation} explains a finite computation
used in the argument, and Appendix~\ref{app:lean-formalization} 
describes a companion formalization of Theorem~\ref{thm:ternary-criteria}
and Corollary~\ref{cor:minimal-ternary-exceptions} in Lean~4.

\section{From binary test lattices to ternary criteria}\label{sec:binary-to-ternary}

The \emph{norm} of a vector \(x\) is \(Q(x)=(x,x)\), and the \emph{minimum}
of a nonzero lattice is its least nonzero norm. We set
\(\minnorm 0=+\infty\) for the zero lattice. A vector of norm \(1\) is a
\emph{unit}, and a vector of norm \(2\) is a \emph{root}. A nonzero
vector \(x\) is \emph{primitive} if \(x=my\) for a lattice vector \(y\)
and an integer \(m\ge1\) implies \(m=1\). Fix a unit \(e\in L\) and write
\(M=e^\perp=\{x\in L:(x,e)=0\}\) for its orthogonal complement in \(L\).
Since \((x,e)\in\Z\) and \(x-(x,e)e\in M\) for every \(x\in L\), we have
\(L=\Z e\orthsum M\). Splitting off units successively gives
\begin{equation}\label{eq:unit-splitting}
  L=I_r\orthsum H,\qquad H\ \text{has no units}.
\end{equation}
Since \(H\) is unit-free, the only units of \(L\) are the \(2r\) signed
coordinate vectors of \(I_r\), so their number determines \(r\). Signed
coordinate permutations of \(I_r\), extended by the identity on \(H\),
carry any unit to \(e\). Thus for every \(T\) we have
\begin{equation}\label{eq:unit-cancellation}
  \la{1}\orthsum T\emb L\quad\Longleftrightarrow\quad T\emb M.
\end{equation}

To apply \eqref{eq:unit-cancellation} to the six ternary test lattices
\(\la{1}\orthsum T\), we first recall a consequence of representing the
six binary test lattices.

\begin{lemma}[Kim--Kim--Oh]\label{lem:binary-rank-five}
If a lattice represents the six binary test lattices in
Table~\ref{tab:binary-and-ternary-tests}, then it contains a
\(2\)-universal sublattice of rank \(5\).
\end{lemma}

\begin{proof}
The six binary test lattices comprise a \(2\)-criterion
set~\cite[Theorem~2]{kim-kim-oh-1999-quinary}, so an ambient lattice
representing all of them must be \(2\)-universal. Kim, Kim, and Oh
moreover recorded two rank bounds%
~\cite[paragraph after Corollary~3.4]{kim-kim-oh-2005-finiteness}: no
\(2\)-universal lattice has rank below \(5\), and every \(2\)-universal
lattice of rank above \(5\) contains a \(2\)-universal sublattice of
smaller rank. The first bound alone does not give the second.

Among the \(2\)-universal sublattices of the ambient lattice, choose one
of least rank; this rank cannot be below \(5\) by the first bound or
above \(5\) by the second. This sublattice need not be an orthogonal
summand.
\end{proof}

Put \(P_d=\G(2,2,d;1,0,1)\). In
\eqref{eq:minimal-rank-universal-lattices} we pair each \(2\)-universal
lattice of rank \(5\) with the \(3\)-universal lattice of rank \(6\)
obtained by adjoining \(\la{1}\). These are the least possible
ranks~\cite[Introduction]{oh-2000-minimal-rank}.
\begin{equation}\label{eq:minimal-rank-universal-lattices}
  \begin{array}{l@{\qquad}l}
    \text{\(2\)-universal, rank \(5\)}
      & \text{\(3\)-universal, rank \(6\)}\\[2pt]
    I_5                         & I_6\\
    I_4\orthsum\la{d}           & I_5\orthsum\la{d}\\
    I_3\orthsum[2,p,d]          & I_4\orthsum[2,p,d]\\
    I_2\orthsum A_2\orthsum\la{d}
      & I_3\orthsum A_2\orthsum\la{d}\\
    I_2\orthsum P_d             & I_3\orthsum P_d
  \end{array}
  \qquad(d\in\{2,3\},\ p\in\{0,1\}).
\end{equation}
Kim, Kim, and Oh classified the eleven lattices of rank \(5\) on the
left~\cite[Theorem~1]{kim-kim-oh-1999-quinary}. For rank \(6\) they
established nine cases on the right and left two candidates%
~\cite[Proposition~3(1)]{kim-kim-oh-1999-quinary}:
\(I_3\orthsum A_2\orthsum\la{2}\) and \(I_3\orthsum A_2\orthsum\la{3}\);
both are \(3\)-universal
by~\cite[Theorem~1.2(i)--(ii)]{kominers-2026-kko-classification}.
The two lists of minimal-rank universal lattices thus correspond entry
by entry.

\begin{proposition}\label{prop:binary-ternary-equivalence}
A lattice \(L\) is \(3\)-universal if and only if
\(L\simeq\la{1}\orthsum M\) for a \(2\)-universal lattice \(M\).
Every \(3\)-universal lattice contains a \(3\)-universal sublattice of
rank \(6\).
\end{proposition}

\begin{proof}
If \(L\) is \(3\)-universal, then it represents \(I_3\), so we may
choose a unit \(e\) in a copy of \(I_3\) and write \(L=\Z e\orthsum M\),
with \(M\) the orthogonal complement of \(e\). Again by \(3\)-universality,
\(\la{1}\orthsum T\) embeds in \(L\) for every binary lattice \(T\).
By \eqref{eq:unit-cancellation}, \(M\) represents every such \(T\) and
hence is \(2\)-universal. Conversely, if \(M\) is \(2\)-universal,
Lemma~\ref{lem:binary-rank-five} gives a \(2\)-universal sublattice
\(N\subseteq M\) of rank \(5\). Then \(\la{1}\orthsum N\) is one of the
\(3\)-universal lattices in \eqref{eq:minimal-rank-universal-lattices}.
Thus \(\la{1}\orthsum M\) contains a \(3\)-universal sublattice of rank
\(6\) and is itself \(3\)-universal.
\end{proof}

It follows from Proposition~\ref{prop:binary-ternary-equivalence} that
the six ternary test lattices under \(\la{1}\orthsum T\) in
Table~\ref{tab:binary-and-ternary-tests} constitute a \(3\)-criterion
set. Indeed, if \(L\) represents all six, then it contains a unit and,
by \eqref{eq:unit-cancellation}, the orthogonal complement of that unit
represents the six binary test lattices. The complement is therefore
\(2\)-universal, so \(L\) is \(3\)-universal by
Proposition~\ref{prop:binary-ternary-equivalence}.

If \(L\) is \(3\)-universal of rank \(6\), then its complement \(M\)
after splitting off a unit is \(2\)-universal of rank \(5\). It
therefore occurs on the left of
\eqref{eq:minimal-rank-universal-lattices}, so \(L\) occurs on the right.

\section{Necessary tests}\label{sec:necessity}

We now prove that every \(3\)-criterion set meets each of the six
disjoint sets indicated in Theorem~\ref{thm:ternary-criteria}: the three
singletons consisting of compulsory lattices and the three sets
\(\mathcal A\), \(\mathcal B\), and \(\mathcal C\).

For a family \(\mathcal H\) of ambient lattices, a ternary lattice is a
\emph{common exception} if no member of \(\mathcal H\) represents it.
We use families of the form
\[
  \mathcal H=\{W\orthsum K:K\in\mathcal K\},
\]
where \(W\) is fixed and \(\mathcal K\) is closed under finite
orthogonal sums, including the empty sum. Let \(\mathcal D\) be the set
of common exceptions of \(\mathcal H\). We can realize \(\mathcal D\)
as the exceptional set of a single member of \(\mathcal H\): By applying
the Kim--Kim--Oh finiteness theorem%
~\cite[Theorem~3.3]{kim-kim-oh-2005-finiteness} to the ternary lattices
outside \(\mathcal D\), we obtain a finite subfamily such that any
lattice representing that subfamily represents every ternary lattice
outside \(\mathcal D\). For each of the \(m\) members of that subfamily,
we choose a representing lattice \(W\orthsum K_i\in\mathcal H\). Then
\begin{equation}\label{eq:lattice-from-finite-subfamily}
  L=W\orthsum(K_1\orthsum\cdots\orthsum K_m)
\end{equation}
represents the finite subfamily and hence every ternary lattice outside
\(\mathcal D\). It belongs to \(\mathcal H\), so it misses every member
of \(\mathcal D\).

If \(\mathcal D\) is nonempty, then the \(L\) constructed in
\eqref{eq:lattice-from-finite-subfamily} is not \(3\)-universal. Any
proposed \(3\)-criterion set disjoint from \(\mathcal D\) is represented
by \(L\) and therefore cannot be a criterion set. In particular, if
\(\mathcal D\) is a singleton, then its one lattice is compulsory for
testing \(3\)-universality.

\begin{lemma}\label{lem:compulsory-unit-and-root-tests}
Every \(3\)-criterion set must contain \(I_3\) and
\(\la{1}\orthsum A_2\).
\end{lemma}

\begin{proof}
For \(I_3\), use the family of lattices \(I_2\orthsum K\) with \(K\)
unit-free. Every ternary lattice other than \(I_3\) splits as
\(I_k\orthsum K\) with \(k\le2\) and \(K\) unit-free, so some member
represents it. No member has three unit directions, and orthogonal sums
of unit-free lattices are unit-free. Thus \(I_3\) is compulsory for
testing \(3\)-universality, recovering a special case
of~\cite[Proposition~3.1]{kominers-2021-eight-universality}.

For \(\la{1}\orthsum A_2\), we use the family of lattices \(I_3\orthsum K\)
with \(K\) unit-free and not representing \(A_2\). A copy of
\(\la{1}\orthsum A_2\) in \(I_3\orthsum K\) would give a copy of \(A_2\)
in \(I_2\orthsum K\) by \eqref{eq:unit-cancellation}. Every root lies
in one of these two summands. Two roots with inner product \(1\) must
lie in the same summand, and all pairings of roots in \(I_2\) are even.
Thus the family misses \(\la{1}\orthsum A_2\). The same argument shows
that the admissible complements are closed under orthogonal sums.

It remains to show that every ternary lattice other than
\(\la{1}\orthsum A_2\) is represented by some member of the family. If
\(T\) contains no \(A_2\), then we may split off its units and use its
unit-free part for \(K\). Otherwise, let \(R\subseteq T\) be a copy of
\(A_2\). Its \emph{saturation} in \(T\) is
\(R^{\mathrm{sat}}=(\Q R)\cap T\), where \(\Q R\) denotes the rational
span of \(R\). We say \(R\) is \emph{saturated in \(T\)} if
\(R=R^{\mathrm{sat}}\). Since
\(3=\det R=[R^{\mathrm{sat}}:R]^2\det R^{\mathrm{sat}}\), we have
\(R=R^{\mathrm{sat}}\).

We extend a basis of \(R\) to one of \(T\) and let \(z\) be a shortest
representative of the added vector modulo \(R\). Comparing \(z\) with
\(z\pm r\) gives \(|(z,r)|\le1\) for every root \(r\in R\). We then
choose simple roots \(\alpha,\beta\) with \((\alpha,\beta)=-1\) for which
both pairings with \(z\) are nonnegative; such a choice is obtained by
ordering the three coordinates of the orthogonal projection of \(z\)
onto the real span of \(R\) in the usual realization of \(A_2\) in
\(I_3\). Since \((z,\alpha)+(z,\beta)=(z,\alpha+\beta)\le1\), the possible
pairs, up to interchange, are
\begin{equation}\label{eq:root-pairing-normal-form}
  \bigl((z,\alpha),(z,\beta)\bigr)=(0,0)\quad\text{or}\quad(1,0).
\end{equation}
Put \(c=Q(z)\). In the first case \(T=R\orthsum\la{c}\). For \(c=1\) we
obtain the excluded lattice \(\la{1}\orthsum A_2\); for \(c\ge2\) we
embed \(R\) in \(I_3\) and take \(K=\la{c}\). In the second case, we
embed the ordered roots as \(e_1-e_2,e_2-e_3\). For \(c=1\) use \(e_1\)
for \(z\), and for \(c=2\) use \(-e_2-e_3\); for \(c\ge3\) use \(e_1+h\),
where \(h\) generates \(K=\la{c-1}\). These vectors give the required
norm and pairings. Thus this family has just one common exception,
\(\la{1}\orthsum A_2\), which is therefore compulsory for testing
\(3\)-universality.
\end{proof}

For the remaining four necessity arguments, we use families that
restrict only the minimum of \(K\). For a fixed lattice \(W\) and
positive integer \(t\), put
\[
  \mathcal H(W,t)=\{W\orthsum K:\minnorm K\ge t\}.
\]
The orthogonal sum of lattices of minimum at least \(t\) again has
minimum at least \(t\).

The following lemma is computer-assisted;
Appendix~\ref{app:finite-computation} reduces it to four bounded
searches.

\begin{lemma}\label{lem:bounded-family-exceptions}
For each pair \((W,t)\) below, the indicated set is precisely the set
of common exceptions of \(\mathcal H(W,t)\).
\begin{center}
  \begin{latticetable}{lcccc}
    \(W\) & \(I_4\orthsum[2,1,4]\) & \(I_3\orthsum P_4\) & \(I_4\) & \(I_5\)\\
    \(t\) & 4 & 4 & 3 & 4\\
    \midrule
    Common exceptions
      & \(\{\la{1,3,3}\}\) & \(\mathcal A\) & \(\mathcal B\) & \(\mathcal C\)\\
  \end{latticetable}
\end{center}
\end{lemma}

To see directly why \(I_5\orthsum K\) with \(\minnorm K\ge4\) misses two
members of \(\mathcal C\), we use the following observation, which also
enters the proof of sufficiency.

\begin{lemma}\label{lem:no-orthogonal-norm-three-pair}
The lattice \(I_3\orthsum\la{2}\) does not represent \(\la{3,3}\).
\end{lemma}

\begin{proof}
Let \(e_1,e_2,e_3\) be the coordinate basis of \(I_3\), and let \(\rho\)
generate the orthogonal summand \(\la{2}\). We show that no two
norm-\(3\) vectors \(x,y\) are orthogonal. A norm-\(3\) vector is either
\(\pm e_1\pm e_2\pm e_3\) or \(\pm e_i\pm\rho\). If both vectors are of
the first kind, then their inner product \((x,y)\) is a sum of three
terms, each \(1\) or \(-1\), so it is odd. If only one vector has a
\(\rho\)-component, then the vectors share exactly one nonzero unit
coordinate, giving \((x,y)=\pm1\). If both have a \(\rho\)-component,
then those components contribute \(\pm2\) to \((x,y)\), while the unit
components contribute at most \(1\) in absolute value. In every case
we have \((x,y)\ne0\).
\end{proof}

An embedding of \(\la{1}\orthsum[2,1,4]\) in \(I_5\orthsum K\) with
\(\minnorm K\ge4\) would put \([2,1,4]\) in \(I_4\orthsum K\). The
norm-\(2\) basis vector must map into \(I_4\). The norm-\(4\) basis
vector must also map into \(I_4\): otherwise it lies entirely in \(K\)
and cannot pair to \(1\) with the first vector. The norm-\(4\) vectors
of \(I_4\) are signed doubles of units or signed sums of all four
coordinate units, and both kinds have even pairing with any root.
For \(\la{2,3,3}\), all three basis vectors would have to map into
\(I_5\). The orthogonal complement of a root there is \(I_3\orthsum\la{2}\),
which has no orthogonal pair of norm-\(3\) vectors by
Lemma~\ref{lem:no-orthogonal-norm-three-pair}.

By the common-exception argument at the start of this section,
Lemmas~\ref{lem:compulsory-unit-and-root-tests}
and~\ref{lem:bounded-family-exceptions} prove necessity in
Theorem~\ref{thm:ternary-criteria}: a \(3\)-criterion set must include
the three compulsory lattices and at least one test lattice from each
of \(\mathcal A\), \(\mathcal B\), and \(\mathcal C\).

\section{Sufficiency}\label{sec:sufficiency}

Suppose that \(L\) represents the three compulsory lattices and a member
of each of \(\mathcal A\), \(\mathcal B\), and \(\mathcal C\). Write
\(L=I_r\orthsum H\) as in \eqref{eq:unit-splitting}. Since \(I_3\) is
represented, we have \(r\ge3\). If \(r\ge6\), then \(L\) contains
\(I_6\). For \(r=3,4,5\), we use the families in
Lemma~\ref{lem:bounded-family-exceptions} to find a rank-\(6\) lattice
from \eqref{eq:minimal-rank-universal-lattices}. If \(H\) has too few
short vectors, then \(L\) misses the corresponding set of alternatives:
\(\mathcal A\) for \(r=3\), \(\mathcal B\) for \(r=4\), and \(\mathcal C\)
for \(r=5\). This argument does not use
Proposition~\ref{prop:binary-ternary-equivalence} directly, but it does
use the \(3\)-universality of the rank-\(6\) lattices in
\eqref{eq:minimal-rank-universal-lattices}, including the two cases
proven in~\cite[Theorem~1.2(i)--(ii)]{kominers-2026-kko-classification}.

\subsubsection*{Case \texorpdfstring{\(r=5\)}{r = 5}: five unit directions}
If \(\minnorm H\ge4\), then Lemma~\ref{lem:bounded-family-exceptions}
excludes every member of \(\mathcal C\). Hence \(H\) has a vector of
norm \(d\in\{2,3\}\), and \(L\) contains \(I_5\orthsum\la{d}\).

\subsubsection*{Case \texorpdfstring{\(r=4\)}{r = 4}: four unit directions}
Representing a member of \(\mathcal B\) forces \(\minnorm H<3\) by
Lemma~\ref{lem:bounded-family-exceptions}, so \(H\) has a root \(\rho\).
The root is primitive, since a proper multiple of a nonzero vector in
\(H\) has norm at least \(8\). Thus \(H\cap\Q\rho=\Z\rho\).

Since \(L\) represents \(\la{1,3,3}\), \eqref{eq:unit-cancellation}
gives two orthogonal norm-\(3\) vectors in \(I_3\orthsum H\). If every
vector of norm at most \(3\) in \(H\) lay in \(\Q\rho\), both would lie
in \(I_3\orthsum\Z\rho\), contrary to
Lemma~\ref{lem:no-orthogonal-norm-three-pair}.

Choose a vector of norm at most \(3\) in \(H\setminus\Q\rho\) and take a
shortest representative of its coset modulo \(\Z\rho\). Its norm is
\(d\in\{2,3\}\), and its pairing with \(\rho\) has absolute value at most
\(1\). Changing a sign if necessary, we obtain \(I_4\orthsum[2,p,d]\) with
\(p=0\) or \(1\).

\subsubsection*{Case \texorpdfstring{\(r=3\)}{r = 3}: three unit directions}
Since \(L\) represents \(\la{1}\orthsum A_2\), unit cancellation
\eqref{eq:unit-cancellation} gives a copy of \(A_2\) in \(I_2\orthsum H\).
As in the proof of Lemma~\ref{lem:compulsory-unit-and-root-tests}, every
root lies in one summand because \(H\) is unit-free. Two roots with
pairing \(1\) must lie in the same summand, and all pairings of roots
in \(I_2\) are even. Thus \(H\) contains a copy \(R\simeq A_2\).
It is saturated in \(H\) since \(\det R=3\) is squarefree. We seek a
vector of norm \(2\) or \(3\) in \(H\) outside \(R\).

If there is none, consider an embedding of \(T\in\mathcal A\) into
\(L\). All its displayed basis vectors except a possible norm-\(4\)
vector map into \(I_3\orthsum R\). If the entire basis maps there, \(T\)
embeds in \(I_3\orthsum P_4\), which contains a copy of \(I_3\orthsum R\).
This contradicts Lemma~\ref{lem:bounded-family-exceptions}.

Otherwise, the image \(w\) of the norm-\(4\) basis vector has
\(H\)-component outside \(R\). That component already has norm \(4\),
so \(w\) lies in \(H\) and is shortest in its coset modulo \(R\).
By \eqref{eq:root-pairing-normal-form}, \(R+\Z w\) is isometric to \(P_4\)
or \(R\orthsum\la{4}\). Either way \(T\) embeds in
\((I_3\orthsum P_4)\orthsum\la{4}\), a member of
\(\mathcal H(I_3\orthsum P_4,4)\), again contradicting
Lemma~\ref{lem:bounded-family-exceptions}.

Now take a shortest representative \(z\) modulo \(R\) of a vector of
norm \(2\) or \(3\) in \(H\) outside \(R\). Its norm is \(d\in\{2,3\}\),
and \eqref{eq:root-pairing-normal-form} makes \(R+\Z z\) isometric to
\(A_2\orthsum\la{d}\) or \(P_d\). For \(P_d\), take \(-\beta,\alpha,z\)
as a basis, with the root notation of \eqref{eq:root-pairing-normal-form}.
Adjoining \(I_3\) gives a lattice from one of the last two rows of
\eqref{eq:minimal-rank-universal-lattices}.

\subsubsection*{Completing the proof}
In every case \(L\) contains a \(3\)-universal lattice from
\eqref{eq:minimal-rank-universal-lattices}. This proves sufficiency in
Theorem~\ref{thm:ternary-criteria}.

The fourteen ternary lattices in Table~\ref{tab:binary-and-ternary-tests}
are pairwise nonisometric (Appendix~\ref{app:finite-computation}).
Hence the six sets that a criterion set must meet are pairwise disjoint.
By our necessity and sufficiency results, the minimal criterion sets
therefore must consist of the three compulsory lattices and one lattice
from each of \(\mathcal A\), \(\mathcal B\), and \(\mathcal C\). The
selections give \(|\mathcal A|\,|\mathcal B|\,|\mathcal C|=48\) distinct
sets---completing the proof of Theorem~\ref{thm:ternary-criteria}.

\section{Exceptional sets}\label{sec:exceptional-sets}
Let \(\mathcal E_n(L)\) be the set of isometry classes of rank-\(n\)
lattices that \(L\) fails to represent. Chan and
Oh~\cite{chan-oh-2022-exceptional-sets} call a set of this form an
\emph{\(n\)-exceptional set}. They show that \(T\) is the sole rank-\(n\)
exception of some lattice \(L\) if and only if \(T\) belongs to every
\(n\)-criterion set~\cite[Proposition~2.1]{chan-oh-2022-exceptional-sets}.

\begin{corollary}\label{cor:minimal-ternary-exceptions}
The inclusion-minimal nonempty \(3\)-exceptional sets are
\[
  \{I_3\},\qquad \{\la{1}\orthsum A_2\},\qquad \{\la{1,3,3}\},
  \qquad \mathcal A,\qquad \mathcal B,\qquad \mathcal C.
\]
In particular, the only lattices that can be the sole ternary exception
are \(I_3\), \(\la{1}\orthsum A_2\), and \(\la{1,3,3}\).
\end{corollary}

\begin{proof}
If \(L\) is not \(3\)-universal, then Theorem~\ref{thm:ternary-criteria}
says that \(L\) either misses a compulsory lattice or misses an entire
set of alternatives \(\mathcal A\), \(\mathcal B\), or \(\mathcal C\).
Thus \(\mathcal E_3(L)\) contains one of the six displayed sets.
Conversely, Lemmas~\ref{lem:compulsory-unit-and-root-tests}
and~\ref{lem:bounded-family-exceptions} realize each displayed set as
the set of common exceptions of a family with \(\mathcal K\) closed
under finite orthogonal sums. The argument at the start of
Section~\ref{sec:necessity} then produces a single lattice whose
exceptional set is exactly that set. Since the six sets are pairwise
disjoint, they are precisely the inclusion-minimal nonempty
\(3\)-exceptional sets.
\end{proof}

\appendix

\section{The finite representation calculation}\label{app:finite-computation}

For each pair \((W,t)\) in Lemma~\ref{lem:bounded-family-exceptions},
we determine which ternary lattices embed in some \(W\orthsum K\) with
\(\minnorm K\ge t\). We first choose a basis for each ternary lattice so
that many Gram matrices can be handled directly. For those that remain,
we search for the components of the three basis images in the fixed
summand \(W\) and ask whether the remaining norms and pairings can be
realized in an admissible \(K\). One choice of components can cover all
sufficiently large values of the last diagonal entry at once. This
leaves a finite list of Gram matrices to check and, when no
representation exists, to identify up to isometry.

\subsection{Reduction of the input}\label{app:gram-reduction}

We choose a basis of the input lattice that bounds its off-diagonal
entries, then give direct representations unless the first two diagonal
entries are small.

Choose a shortest nonzero vector of a ternary lattice \(T\). It is
primitive in \(T\), as dividing it by an integer greater than \(1\)
would give a shorter nonzero vector if the quotient lay in \(T\).
A primitive vector extends to an integral basis. Among the extensions,
choose one minimizing the sum of the last two norms, and order those two
vectors so that the Gram matrix \(G=\G(a,b,c;u,v,w)\) has \(a\le b\le c\).
Replacing a later basis vector by its sum or difference with an earlier
one gives \(2|u|,2|v|\le a\) and \(2|w|\le b\). We negate the second or
third basis vector as needed to make its pairing with the first
nonnegative. If one of those pairings is zero, we can also make \(w\)
nonnegative by negating a vector whose pairing with the first is zero.
Thus we may assume
\begin{equation}\label{eq:reduced-gram-bounds}
  0\le u,v\le\lfloor a/2\rfloor,\qquad
  |w|\le\lfloor b/2\rfloor,\qquad
  w\ge0\text{ if }uv=0.
\end{equation}

For the basis chosen above, \(a=\minnorm T\), so if \(a\ge t\) then
\(K=T\) suffices. For \(a<t\) and \(b\ge5\), take
\(x=e_1+\cdots+e_a\) in the unit summand of \(W\) (of rank at least \(3\)
in each case), and take \(y=ue_1\), \(z=ve_2\) as the \(W\)-components
of the other basis images. These give \((x,y)=u\) and \((x,z)=v\),
including when \(a=1\), since then \(u=v=0\). Since \(a\le3\), both
\(u\) and \(v\) are at most \(1\). The remaining Gram matrix is the
positive-definite binary matrix \([b-u^2,w,c-v^2]\), with minimum at
least \(4\). On either coordinate axis this follows from \(b-1\ge4\).
At integral coordinates \(s,h\) with \(sh\ne0\), the value is at least
\[
  (b-1)(|s|-|h|)^2
  +\bigl(2(b-1)-2\lfloor b/2\rfloor\bigr)|sh|\ge4.
\]
Taking the residual binary lattice for \(K\) handles all \(b\ge5\).

It remains to cover \(1\le a<t\), \(a\le b\le4\). In this range the
search checks all positive-definite matrices satisfying
\eqref{eq:reduced-gram-bounds}, even if their first basis vector is not
shortest. Some isometry classes may therefore occur more than once.

\subsection{Large last diagonal entries}\label{app:large-last-entry}

We now look for a single choice of components in \(W\) that gives a
representation for every last diagonal entry \(c\ge8\), allowing \(K\)
to depend on \(c\).

Fix the other five entries \((a,b,u,v,w)\), with \(1\le a<t\),
\(a\le b\le4\), and the pairing bounds in \eqref{eq:reduced-gram-bounds}.
We call such a tuple a \emph{pattern}. For each pattern, we enumerate
possible \(W\)-components \(x,y,z\) of the three basis images, with
\[
  Q(x)=a,\quad Q(y)\le b,\quad n=Q(z)\le8,\qquad
  (x,y)=u,\quad (x,z)=v.
\]
Since \(a<t\), the first basis image must lie entirely in \(W\). To
complete the other two basis images, their components in \(K\) must
supply the norms and pairing not already supplied by \(y,z\). Thus
these two \(K\)-components must have residual Gram matrix
\begin{equation}\label{eq:residual-gram-matrix}
  R_c=[d,e,c-n],\qquad d=b-Q(y),\qquad e=w-(y,z).
\end{equation}
For every pattern the search finds a triple satisfying one of the
following conditions:
\begin{equation}\label{eq:large-entry-certificate}
  d=e=0,\quad 8-n\ge t
  \qquad\text{or}\qquad
  d\ge t,\quad d(8-n-t)\ge e^2.
\end{equation}
Either condition works for \emph{every} \(c\ge8\). In the first case
take \(K=\la{c-n}\) and use zero for the first residual component and
a generator of \(K\) for the second. In the second case \(R_c\) is
positive definite. For integers \(s,h\) with \(h\ne0\), completing the
square gives
\[
  ds^2+2esh+(c-n)h^2
  =d(s+eh/d)^2+(c-n-e^2/d)h^2\ge t.
\]
If \(h=0\) and \(s\ne0\), the value is \(ds^2\ge d\ge t\). Thus the
binary lattice with Gram matrix \(R_c\) can serve as \(K\).

\subsection{The remaining Gram matrices}\label{app:small-gram-matrices}

We check each remaining positive-definite Gram matrix, with \(b\le c<8\),
for an admissible choice of components. Any embedding gives a triple
\(x,y,z\) among those above, since \(Q(z)\le c\).

For a given triple, a completion exists if and only if the residual
matrix \(R_c\) in \eqref{eq:residual-gram-matrix} is positive semidefinite
and every positive value it takes on \(\Z^2\) is at least \(t\).
Necessity follows because these values are the norms of integral
combinations of the two components in \(K\). For sufficiency, quotient
\(\Z^2\) by the integral kernel of \(R_c\). The kernel is saturated, so
the quotient is free and its induced form is positive definite with
minimum at least \(t\). Take this quotient for \(K\) and use the images
of the coordinate vectors for the two required components. The resulting
map from \(T\) is injective because its full Gram matrix is positive
definite.

To check the minimum, write \(R_c=[d,e,f]\) with \(f=c-n\), and suppose
it is positive semidefinite. Rank \(0\) always works. At rank \(1\),
write \(R_c=m\,vv^{\mathsf T}\) with \(v\) an integral column spanning the
rational image of \(R_c\), chosen with coprime coordinates. Then the
entries of \(vv^{\mathsf T}\) are coprime and \(v^{\mathsf T}x\) ranges
over \(\Z\) as \(x\) ranges over \(\Z^2\). Hence \(m=\gcd(d,e,f)\) is
integral and is the least positive value. At rank \(2\), put
\(\delta=df-e^2>0\). First check \(d,f\ge t\). Completing the square
shows that a value below \(t\) with \(h\ne0\) requires
\(1\le h^2\le d(t-1)/\delta\). For each positive \(h\) in this range,
check \(\lfloor-eh/d\rfloor\) and \(\lceil-eh/d\rceil\) for the first
coordinate. Changing both signs covers negative \(h\).

\begin{table}[htbp]
  \caption{Search counts for Lemma~\ref{lem:bounded-family-exceptions}.
    For each pattern \((a,b,u,v,w)\), one choice of components in \(W\)
    works for all \(c\ge8\). The last three columns count positive-definite
    Gram matrices with \(c<8\), those that are unrepresented, and their
    exceptional isometry classes.}
  \label{tab:finite-search-counts}
  \centering
  \begin{latticetable}{lrcccc}
    \(W\) & \(t\)
      & \shortstack{Patterns covered\\for \(c\ge8\)}
      & \shortstack{Gram matrices\\with \(c<8\)}
      & \shortstack{Unrepresented\\matrices}
      & \shortstack{Exceptional\\isometry classes}\\
    \midrule
    \(I_4\orthsum[2,1,4]\) & 4 & 63 & 296 & 1 & 1\\
    \(I_3\orthsum P_4\)    & 4 & 63 & 296 & 8 & 4\\
    \(I_4\)                & 3 & 40 & 195 & 8 & 3\\
    \(I_5\)                & 4 & 63 & 296 & 4 & 4\\
  \end{latticetable}
\end{table}

\subsection{Exhaustiveness and isometry classes}\label{app:exhaustiveness-and-isometry}

We explain why the search misses no possible representations and how
the unrepresented matrices determine the exceptional isometry classes.

First, the norm bound gives a finite list of components to consider.
For a positive-definite Gram matrix \(M\), Cauchy--Schwarz gives
\(x_i^2\le Q(x)(M^{-1})_{ii}\). The largest diagonal entry of the inverse
is \(4/5\) for \(P_4\), \(4/7\) for \([2,1,4]\), and \(1\) for each
unit block. Thus for each of the four choices of \(W\), every vector
of norm at most \(8\) lies in the coordinate box
\(\{-2,-1,0,1,2\}^{\operatorname{rank} W}\).

We can reduce this list further without changing which triples occur up
to isometry. Apply signed coordinate permutations in the unit summand
of \(W\) to put the unit coordinates of \(x\) in the form
\((1,\ldots,1,0,\ldots,0)\); this is possible because \(Q(x)\le3\).
Within that summand, with \(x\) fixed, sort the coordinates of \(y\)
where \(x\) is \(1\); where \(x\) is \(0\), make the coordinates of
\(y\) nonnegative and sort them. These operations act on all three
vectors simultaneously and preserve all norms and pairings. After
fixing \(x,y\) this way, the search considers every \(z\) in the box
with the prescribed norm bound and pairing \((x,z)=v\), without any
further normalization. Thus every triple that can complete a
representation has a triple in the search with the same norms and
pairings.

Table~\ref{tab:finite-search-counts} gives the counts. For each
unrepresented Gram matrix, we compare it with the listed representatives
of the same determinant. The inverse-diagonal bound gives a finite
search for the possible images of each basis vector at its prescribed
norm. An embedding between lattices of equal rank and equal determinant
has index \(1\) and hence is an isometry. For each family, every
unrepresented matrix matches exactly one of its listed representatives,
and every representative for that family occurs. This identifies the
common exceptions of Lemma~\ref{lem:bounded-family-exceptions}. The same
isometry check shows that the fourteen ternary lattices in
Table~\ref{tab:binary-and-ternary-tests} are pairwise nonisometric.

The norm search also gives minima \(3,2,3,3\), in table order, for the
four ternary lattices written as \(\G\) in
Table~\ref{tab:binary-and-ternary-tests}. In an orthogonal decomposition,
a vector with nonzero components in two summands would have norm at
least twice the lattice minimum. Each displayed basis vector has norm
below that bound, so it belongs entirely to a single summand. Basis
vectors with nonzero inner product must belong to the same summand. In
each of the four matrices the three basis vectors are connected by such
pairings. They therefore all belong to one summand, which must be the
entire lattice. These four lattices are orthogonally indecomposable;
the other ternary test lattices in the table are explicit orthogonal
sums. The indecomposable choices number \(1\), \(1\), and \(2\) in
\(\mathcal A\), \(\mathcal B\), and \(\mathcal C\), respectively, giving
exactly two minimal criterion sets with all three noncompulsory ternary
test lattices indecomposable.

\subsection{Reproducing the computation}\label{app:reproducing-computation}

The companion repository is on GitHub at \url{https://github.com/scduko/Kim-Kim-Oh-Classification}.

The
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/blob/7fd1afa714c53c71f2bf0b7a8152d23d23c37dce/python/universality_criteria/README.md}{Python supplement}
in release
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/releases/tag/v5.1}{\texttt{v5.1}}
reproduces Table~\ref{tab:finite-search-counts} and writes the \(48\)
minimal criterion sets to a CSV file. The checker uses exact integer
arithmetic and the Python standard library (Python~3.9 or later).
Each CSV row gives a set number and its six Gram matrices, encoded by
\((a,b,c,u,v,w)\).

To reproduce the computation and compare both outputs with the reference
files, run the following commands from \path{python/universality_criteria/}
in the release:
\begin{shellcommands}
python3 verify_ternary_criteria.py --csv check.csv > check.txt
cmp expected_output/criteria_verification.txt check.txt
cmp expected_output/Ternary_criteria_48.csv check.csv
\end{shellcommands}
Both comparisons should succeed silently.

\section{Formal verification in Lean}\label{app:lean-formalization}

The same release,
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/releases/tag/v5.1}{\texttt{v5.1}},
contains a formalization of the main results in
Lean~4~\cite{de-moura-ullrich-2021-lean4}. In
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/blob/7fd1afa714c53c71f2bf0b7a8152d23d23c37dce/lean/KimKimOh/Results.lean}{\texttt{KimKimOh.Results}},
Theorem~\ref{thm:ternary-criteria} and
Corollary~\ref{cor:minimal-ternary-exceptions} are
\texttt{theorem\_1\_1} and \texttt{corollary\_4\_1}, respectively, in
the namespace \texttt{KimKimOh.MinimalCriteria}. The latter declaration
retains the corollary's earlier numbering.

The proofs use the same six families for necessity and the same cases
by number of unit directions for sufficiency. They differ in how the
witnesses are assembled and checked and in how the binary sufficiency
result enters the argument.

\subsubsection*{Necessity}
For each family, both proofs obtain one ambient lattice whose exceptions
are exactly the common exceptions of that family. In
Section~\ref{sec:necessity}, we use the Kim--Kim--Oh finiteness
theorem~\cite{kim-kim-oh-2005-finiteness} to reduce the ternary lattices
outside the exception set to a finite subfamily, then assemble a witness
by orthogonal sums. The Lean development instead constructs, for each
family, an admissible complement \(K_*\) that represents every admissible
complement of rank at most \(3\). This rank bound suffices because the
three projected basis images generate a sublattice of rank at most \(3\).
Thus \(W\orthsum K_*\) represents every ternary lattice represented by
some \(W\orthsum K\) in the family.

\subsubsection*{Finite calculation}
Both proofs use the same Gram reduction, residual binary matrices, and
cutoff \(c=8\). The Python checker in Appendix~\ref{app:finite-computation}
searches for representations and identifies exceptions. A separate
program,
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/blob/7fd1afa714c53c71f2bf0b7a8152d23d23c37dce/lean/scripts/universality_criteria/gen_criteria.py}{\texttt{gen\_criteria.py}},
generates certificates that Lean checks. For each pattern, the tail
certificate gives a triple of components in \(W\) valid for every
\(c\ge8\). For each positive-definite input in the remaining range
\(b\le c<8\), the certificate gives either a triple with an admissible
residual matrix or an explicit isometry to a listed exceptional
representative. In each of the four bounded searches of
Appendix~\ref{app:finite-computation}, a separate kernel check excludes
each listed representative: for every candidate triple, the residual
form takes a negative value or a value in \(\{1,\ldots,t-1\}\) at one
of eight fixed test vectors. The Lean proof does not assume the correctness of
either Python program.

To regenerate the certificate data in memory and compare them with
\path{Data.lean} without writing to the file, run the following command
from \path{lean/}:
\begin{shellcommands}
python3 -I scripts/universality_criteria/gen_criteria.py --check
\end{shellcommands}

\subsubsection*{Sufficiency and the binary criterion}
Both proofs find a rank-\(6\) sublattice from
\eqref{eq:minimal-rank-universal-lattices} and use its \(3\)-universality.
Where Lemma~\ref{lem:binary-rank-five} invokes the binary criterion and
rank bounds, Lean adjoins a unit and applies the rank-\(6\) sublattice
argument of Section~\ref{sec:sufficiency} to the six unit
lifts. Canceling the unit gives a rank-\(5\) sublattice from the left
column of \eqref{eq:minimal-rank-universal-lattices}; the \(2\)-universality
of the lattices in that column then gives binary sufficiency. The
companion development~\cite{kominers-2026-kko-classification} supplies
the universality of the listed lattices and formalizes the Kim--Kim--Oh
classification.

The development uses Mathlib~\cite{mathlib-community-2020-mathlib},
as well as the genus representation and mass formula results of
Jonathan Hanke's
\href{https://github.com/jonhanke/quadratic-forms-lean}{\texttt{QuadFormsKB}}%
~\cite{hanke-2026-quadformskb}.

The
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/blob/7fd1afa714c53c71f2bf0b7a8152d23d23c37dce/lean/docs/UNIVERSALITY_CRITERIA.md}{proof guide}
maps the arguments to declarations and gives build instructions for the
pinned Lean~4.36.0 toolchain. The
\href{https://github.com/scduko/Kim-Kim-Oh-Classification/blob/7fd1afa714c53c71f2bf0b7a8152d23d23c37dce/lean/docs/STATUS.md}{verification record}
reports that the two main declarations depend only on propositional
extensionality, classical choice, and quotient soundness.

\section*{Acknowledgments}

I am grateful to Aaron Tievsky for introducing me to quadratic forms
and to the work of Kim, Kim, and Oh~\cite{kim-kim-oh-1999-quinary} more
than twenty years ago. I appreciate comments at that time from Ellen
Dickstein Kominers, Paul Kominers, William Kominers, Chris Mihelich,
Antoni Rangachev, John Rickert, Jenny Sendova, Chris Skinner, Larry
Washington, Susan Schwartz Wildstrom, and many others; and more recently
from Glenn Bruda, Noam~D.~Elkies, Ben Golub, Vita Kala, Steven~J.\ 
Miller, Joachim Neu, Byeong-Kweon Oh, Ken Ono, Igor Rapinchuk, Tim
Roughgarden, and Jesse Shapiro. 

My earliest thinking about this problem was supported by a Research
Science Institute summer scholarship at MIT, and the work was completed
while I was visiting the Technological Innovation, Entrepreneurship, and
Strategic Management (TIES) Group at the MIT Sloan School of Management.
I greatly appreciate their hospitality.

\section*{Use of generative AI}

I used LLMs to assist with computations, coding, and synthesis in the
preparation of this article, including GPT-6.2 Astra, Claude Opus 5.5,
and Gemini 4 Neon (all accessed in part via Poe with the support of
Quora, where I am an advisor). Mira Dot (an OpenAI assistant) provided
extremely helpful research assistance and commentary. The choice of
problem, the methods, and the final written form are my own; and of course
any errors remain my responsibility.


\begin{thebibliography}{14}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Bhargava(2000)]{bhargava-2000-fifteen-theorem}
Manjul Bhargava.
\newblock On the {Conway--Schneeberger} fifteen theorem.
\newblock In Eva Bayer-Fluckiger, David Lewis, and Andrew Ranicki, editors,
  \emph{Quadratic Forms and Their Applications}, volume 272 of
  \emph{Contemporary Mathematics}, pages 27--37. American Mathematical Society,
  Providence, RI, 2000.
\newblock \doi{10.1090/conm/272/04395}.

\bibitem[Chan and Oh(2022)]{chan-oh-2022-exceptional-sets}
Wai~Kiu Chan and Byeong-Kweon Oh.
\newblock On the exceptional sets of integral quadratic forms.
\newblock \emph{International Mathematics Research Notices}, 2022\penalty0
  (11):\penalty0 8347--8369, 2022.
\newblock \doi{10.1093/imrn/rnaa382}.

\bibitem[de~Moura and Ullrich(2021)]{de-moura-ullrich-2021-lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {Lean 4} theorem prover and programming language.
\newblock In Andr{\'e} Platzer and Geoff Sutcliffe, editors, \emph{Automated
  Deduction -- {CADE} 28}, volume 12699 of \emph{Lecture Notes in Computer
  Science}, pages 625--635, Cham, 2021. Springer.
\newblock \doi{10.1007/978-3-030-79876-5_37}.

\bibitem[Elkies et~al.(2013)Elkies, Kane, and
  Kominers]{elkies-kane-kominers-2013-criteria}
Noam~D. Elkies, Daniel~M. Kane, and Scott~Duke Kominers.
\newblock Minimal {$\mathcal{S}$}-universality criteria may vary in size.
\newblock \emph{Journal de Th{\'e}orie des Nombres de Bordeaux}, 25\penalty0
  (3):\penalty0 557--563, 2013.
\newblock \doi{10.5802/jtnb.848}.

\bibitem[Hanke(2026)]{hanke-2026-quadformskb}
Jonathan Hanke.
\newblock Quadratic forms over number fields in {Lean~4} ({QuadFormsKB}).
\newblock \href{https://doi.org/10.5281/zenodo.24348425}{Software, version
  0.6.1}, 2026.

\bibitem[Kim et~al.(1999)Kim, Kim, and Oh]{kim-kim-oh-1999-quinary}
Byeong~Moon Kim, Myung-Hwan Kim, and Byeong-Kweon Oh.
\newblock {$2$-universal positive definite integral quinary quadratic forms}.
\newblock In Myung-Hwan Kim, John~S. Hsia, Yoshiyuki Kitaoka, and Rainer
  Schulze-Pillot, editors, \emph{Integral Quadratic Forms and Lattices}, volume
  249 of \emph{Contemporary Mathematics}, pages 51--62. American Mathematical
  Society, Providence, RI, 1999.
\newblock \doi{10.1090/conm/249/03747}.

\bibitem[Kim et~al.(2005)Kim, Kim, and Oh]{kim-kim-oh-2005-finiteness}
Byeong~Moon Kim, Myung-Hwan Kim, and Byeong-Kweon Oh.
\newblock A finiteness theorem for representability of quadratic forms by
  forms.
\newblock \emph{Journal f{\"u}r die reine und angewandte Mathematik},
  581:\penalty0 23--30, 2005.
\newblock \doi{10.1515/crll.2005.2005.581.23}.

\bibitem[Kim et~al.(2022)Kim, Lee, and Oh]{kim-lee-oh-2022-criteria}
Kyoungmin Kim, Jeongwon Lee, and Byeong-Kweon Oh.
\newblock Minimal universality criterion sets on the representations of binary
  quadratic forms.
\newblock \emph{Journal of Number Theory}, 238:\penalty0 37--59, 2022.
\newblock \doi{10.1016/j.jnt.2021.08.002}.

\bibitem[Kominers(2004)]{kominers-2004-universality}
Scott~Duke Kominers.
\newblock On universality properties of positive-definite integral quadratic
  forms.
\newblock Research Science Institute paper, 2004.

\bibitem[Kominers(2008)]{kominers-2008-binary-criteria}
Scott~Duke Kominers.
\newblock Uniqueness of the {$2$}-universality criterion.
\newblock \emph{Note di Matematica}, 28\penalty0 (2):\penalty0 203--206, 2008.
\newblock \doi{10.1285/i15900932v28n2p203}.

\bibitem[Kominers(2021)]{kominers-2021-eight-universality}
Scott~Duke Kominers.
\newblock {Oh}'s {$8$}-universality criterion is unique.
\newblock \emph{Kyungpook Mathematical Journal}, 61\penalty0 (3):\penalty0
  455--459, 2021.
\newblock \doi{10.5666/KMJ.2021.61.3.455}.

\bibitem[Kominers(2026)]{kominers-2026-kko-classification}
Scott~Duke Kominers.
\newblock Completing the {Kim--Kim--Oh} classification of minimal-rank
  {$n$}-universal lattices for {$2\le n\le 8$}.
\newblock Preprint,
  \href{https://hexagonmath.org/2611.00952v1}{hexagon:2611.00952v1}, 2026.

\bibitem[Oh(2000)]{oh-2000-minimal-rank}
Byeong-Kweon Oh.
\newblock Universal {$\mathbb{Z}$}-lattices of minimal rank.
\newblock \emph{Proceedings of the American Mathematical Society}, 128\penalty0
  (3):\penalty0 683--689, 2000.
\newblock \doi{10.1090/S0002-9939-99-05254-5}.

\bibitem[{The mathlib Community}(2020)]{mathlib-community-2020-mathlib}
{The mathlib Community}.
\newblock The {Lean} mathematical library.
\newblock In Jasmin Blanchette and C{\u a}t{\u a}lin Hri{\c t}cu, editors,
  \emph{Proceedings of the 9th ACM SIGPLAN International Conference on
  Certified Programs and Proofs}, CPP '20, pages 367--381, New York, NY, USA,
  2020. Association for Computing Machinery.
\newblock \doi{10.1145/3372885.3373824}.

\end{thebibliography}
\end{document}